\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\title{Modular and Distributive Lattices, Dedekind's Criterion, and Birkhoff's Finite Representation Theorem in Lean~4}
\author{Contributed by Jaden Wong}
\date{December 26, 2026}

\begin{document}
\sloppy
\maketitle

\begin{abstract}
We present a self-contained, zero-import Lean~4.37.1 formalization (\texttt{DistributiveBirkhoff.lean}, namespace \texttt{DistributiveBirkhoff}) developing the structural theory of modular and distributive lattices together with Birkhoff's finite representation theorem. Without Mathlib, \texttt{sorry}, \texttt{native\_decide}, or custom axioms, we machine-check: (i) the exact round-trip equivalence between order-theoretic lattices (posets with binary suprema and infima) and algebraic lattices (two commutative, associative, absorptive operations), alongside duality, lattice homomorphisms, embeddings, isomorphisms, sublattices, and products; (ii) the modular identity, its self-duality, isomorphism invariance, comparable cancellation, the Diamond Isomorphism Theorem $[a \sqcap b, a] \cong [b, a \sqcup b]$, and Dedekind's characterization that a lattice is modular if and only if it contains no sublattice isomorphic to the pentagon $N_5$; (iii) distributive lattices, equivalence of the two distributive laws, unconditional cancellation, and Birkhoff's characterization that a lattice is distributive if and only if it contains neither $N_5$ nor the diamond $M_3$ as a sublattice; (iv) finite lattices, constructed bottom and top bounds, join-irreducible and join-prime elements (with their equivalence in distributive lattices), and finite join-irreducible decomposition by strong induction; and (v) the lattice $\mathcal{O}(P)$ of down-sets of a poset $P$, the order isomorphism $P \cong J(\mathcal{O}(P))$ for finite posets, Birkhoff's finite representation theorem yielding an explicit lattice isomorphism $L \cong \mathcal{O}(J(L))$ for every finite distributive lattice $L$, uniqueness of the representing poset up to order isomorphism, and embedding into the powerset lattice on $J(L)$. All 34 audited declarations compile under Lean~4.37.1 with exit code~0, zero warnings, zero \texttt{sorry}s, and only standard Lean axioms (11 declarations depend on no axioms at all, while the remainder use subsets of \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}).
\end{abstract}


\section{Introduction}
Lattice theory unifies order-theoretic and algebraic perspectives on partially ordered sets equipped with binary least upper bounds (joins) and greatest lower bounds (meets) \cite{birkhoff1967,gratzer2011,davey2002}. Two fundamental classes sit at the center of the subject: \emph{modular lattices}, which capture the lattice behavior of normal subgroups and linear subspaces, and \emph{distributive lattices}, which model rings of sets and order ideals. Their structural classifications via forbidden five-element sublattices---Dedekind's $N_5$-free theorem \cite{dedekind1900} and Birkhoff's $M_3/N_5$-free theorem \cite{birkhoff1967}---and Birkhoff's representation theorem $L \cong \mathcal{O}(J(L))$ for finite distributive lattices \cite{birkhoff1937} are cornerstones of discrete mathematics and universal algebra.

This manuscript accompanies a single-file, zero-import Lean~4.37.1 formalization (\texttt{DistributiveBirkhoff.lean}, namespace \texttt{DistributiveBirkhoff}). Every definition, lemma, and theorem is verified directly by the Lean~4.37.1 kernel \cite{moura2021} using only Lean's core library---with no Mathlib dependencies, no \texttt{sorry}, no \texttt{native\_decide}, and no custom axioms. The complete verification transcript and \texttt{\#print axioms} audit of 34 declarations are archived in \texttt{anc/verification.log}.

\section{Posets and the Order--Algebra Equivalence}

We define a poset $P$ on a carrier $\alpha$ (\texttt{Poset}) by reflexivity, transitivity, and antisymmetry of $\le$, with derived strict order $x < y \iff x \le y \land x \ne y$ (\texttt{Poset.lt}, proved equivalent to $x \le y \land \neg(y \le x)$ in \texttt{Poset.lt\_iff\_le\_not\_le}), dual poset $P^{\mathrm{op}}$ (\texttt{Poset.dual}), and order isomorphisms (\texttt{Poset.OrderIso}).

\begin{definition}[Order and Algebraic Lattices]
\begin{enumerate}
\item An \emph{order-theoretic lattice} (\texttt{OrderLattice}) is a poset equipped with operations $\sup, \inf$ such that $\sup(a, b)$ is a least upper bound (\texttt{IsLUB}) and $\inf(a, b)$ is a greatest lower bound (\texttt{IsGLB}) of $a$ and $b$.
\item An \emph{algebraic lattice} (\texttt{AlgLattice}) is a type equipped with binary operations $\sqcup, \sqcap$ satisfying commutativity, associativity, and the two absorption laws $a \sqcup (a \sqcap b) = a$ and $a \sqcap (a \sqcup b) = a$.
\end{enumerate}
\end{definition}

From absorption alone we derive idempotence ($a \sqcup a = a$ and $a \sqcap a = a$; \texttt{join\_idem}, \texttt{meet\_idem}), define the induced order by $a \le b :\iff a \sqcup b = b$, and establish the dual characterization $a \le b \iff a \sqcap b = a$ (\texttt{le\_iff\_meet\_eq}).

\begin{theorem}[Order--Algebra Equivalence]
Let $\mathrm{toOrderLattice} : \mathrm{AlgLattice}\,\alpha \to \mathrm{OrderLattice}\,\alpha$ and $\mathrm{toAlgLattice} : \mathrm{OrderLattice}\,\alpha \to \mathrm{AlgLattice}\,\alpha$ be the canonical translations. Then:
\begin{enumerate}
\item For every algebraic lattice $L$, $\mathrm{toAlgLattice}(\mathrm{toOrderLattice}(L)) = L$ (\texttt{alg\_to\_order\_to\_alg}).
\item For every order-theoretic lattice $L$, $\mathrm{toOrderLattice}(\mathrm{toAlgLattice}(L))$ has the exact same order relation $\le$, supremum, and infimum as $L$ (\texttt{order\_to\_alg\_to\_order}).
\end{enumerate}
\end{theorem}

The formalization also builds the duality involution $L^{\mathrm{op}}$ (\texttt{AlgLattice.dual}, with $L^{\mathrm{op}} \le$ reversing $\le$ in \texttt{dual\_le\_iff}), lattice homomorphisms (\texttt{LatticeHom}), embeddings (injective homomorphisms, proved to reflect $\le$ in \texttt{map\_le\_iff\_of\_injective}), lattice isomorphisms (\texttt{LatticeIso}, closed under reflexivity, symmetry, and transitivity), sublattices (\texttt{Sublattice}), and direct products (\texttt{prodLattice}).

\section{Modular Lattices and Dedekind's $N_5$-Free Criterion}

We define the two canonical five-element non-distributive lattices explicitly as inductive types: the pentagon $N_5$ (\texttt{bot < b < a < top} with complement $c$; \texttt{N5.lattice}) and the diamond $M_3$ (\texttt{bot < x, y, z < top}; \texttt{M3.lattice}), verifying all lattice axioms by finite case analysis without \texttt{native\_decide}. A lattice $L$ satisfies \texttt{ContainsN5 L} (resp.\ \texttt{ContainsM3 L}) if there exists an injective lattice homomorphism $N_5 \hookrightarrow L$ (resp.\ $M_3 \hookrightarrow L$).

\begin{definition}[Modularity]
An algebraic lattice $L$ is \emph{modular} (\texttt{IsModular L}) if for all $a, b, c \in L$,
\[
c \le a \implies c \sqcup (a \sqcap b) = a \sqcap (c \sqcup b).
\]
\end{definition}

The weaker inequality $c \sqcup (a \sqcap b) \le a \sqcap (c \sqcup b)$ holds in every lattice (\texttt{modular\_ineq}), giving the equivalent one-sided formulation \texttt{isModular\_iff\_le}. We verify self-duality (\texttt{isModular\_dual}), inheritance along embeddings (\texttt{IsModular.of\_embedding}), invariance under isomorphism (\texttt{isModular\_iff\_of\_iso}), and comparable cancellation: if $b \le a$, $a \sqcup c = b \sqcup c$, and $a \sqcap c = b \sqcap c$, then $a = b$ (\texttt{modular\_cancel}). Direct checks establish that $N_5$ is not modular (\texttt{n5\_not\_modular}) whereas $M_3$ is modular (\texttt{m3\_is\_modular}).

\begin{theorem}[Dedekind's Modularity Criterion]
An algebraic lattice $L$ is modular if and only if it contains no sublattice isomorphic to $N_5$ (\texttt{dedekind\_modular\_iff\_n5\_free}):
\[
\mathrm{IsModular}(L) \iff \neg\,\mathrm{ContainsN5}(L).
\]
\end{theorem}
\begin{proof}
If $f : N_5 \hookrightarrow L$ is a lattice embedding and $L$ is modular, then \texttt{IsModular.of\_embedding} implies $N_5$ is modular, contradicting \texttt{n5\_not\_modular}. Conversely, suppose $L$ is not modular, so there exist $a, b, c \in L$ with $c \le a$ and $p := c \sqcup (a \sqcap b) \ne a \sqcap (c \sqcup b) =: q$. Define
\[
o := a \sqcap b, \qquad p := c \sqcup (a \sqcap b), \qquad q := a \sqcap (c \sqcup b), \qquad r := b, \qquad i := c \sqcup b.
\]
Then $o \le p \le q \le i$ and $o \le r \le i$. Absorption yields $p \sqcup r = i$ and $q \sqcap r = o$, and monotonicity with $p \le q$ forces $q \sqcup r = i$ and $p \sqcap r = o$. All ten pairs among $\{o, p, q, r, i\}$ are distinct: if $o = p$, then $q = q \sqcap i = q \sqcap (o \sqcup r) = q \sqcap r = o = p$; if $q = i$, then $p = p \sqcup o = p \sqcup (i \sqcap r) = p \sqcup r = i = q$; the remaining equalities similarly collapse $p$ and $q$. Mapping $(\bot, b, a, c, \top) \mapsto (o, p, q, r, i)$ produces a lattice embedding $N_5 \hookrightarrow L$.
\end{proof}

As an immediate structural consequence of modularity, we formalize the Diamond Isomorphism Theorem on interval sublattices \texttt{intervalSublattice}:

\begin{theorem}[Diamond Isomorphism Theorem]
If $L$ is a modular lattice and $a, b \in L$, then the maps $x \mapsto x \sqcup b$ and $y \mapsto y \sqcap a$ define a lattice isomorphism (\texttt{modular\_diamond\_iso}):
\[
[a \sqcap b,\, a] \cong [b,\, a \sqcup b].
\]
\end{theorem}

\section{Distributive Lattices and Birkhoff's $M_3/N_5$-Free Theorem}

A lattice $L$ is \emph{distributive} (\texttt{IsDistributive L}) if $a \sqcap (b \sqcup c) = (a \sqcap b) \sqcup (a \sqcap c)$ for all $a, b, c \in L$, and \emph{dual-distributive} (\texttt{IsDualDistributive L}) if $a \sqcup (b \sqcap c) = (a \sqcup b) \sqcap (a \sqcup c)$. We prove that the two identities are equivalent in every lattice (\texttt{isDistributive\_iff\_dual}), yielding self-duality (\texttt{isDistributive\_dual}). Every distributive lattice is modular (\texttt{IsDistributive.isModular}) and satisfies unconditional cancellation: $a \sqcup c = b \sqcup c$ and $a \sqcap c = b \sqcap c$ imply $a = b$ (\texttt{IsDistributive.cancel}). Distributivity is preserved by direct products (\texttt{IsDistributive.prod}) and inherited along embeddings (\texttt{IsDistributive.of\_embedding}). We verify that neither $M_3$ (\texttt{m3\_not\_distributive}) nor $N_5$ (\texttt{n5\_not\_distributive}) is distributive.

\begin{theorem}[Birkhoff's Distributive Lattice Characterization]
An algebraic lattice $L$ is distributive if and only if it contains neither $N_5$ nor $M_3$ as a sublattice (\texttt{birkhoff\_distributive\_iff\_m3\_n5\_free}):
\[
\mathrm{IsDistributive}(L) \iff \neg\,\mathrm{ContainsN5}(L) \land \neg\,\mathrm{ContainsM3}(L).
\]
\end{theorem}
\begin{proof}
Necessity follows from inheritance of distributivity along embeddings together with \texttt{n5\_not\_distributive} and \texttt{m3\_not\_distributive}. Conversely, assume $L$ contains neither $N_5$ nor $M_3$. By Dedekind's theorem (\texttt{dedekind\_modular\_iff\_n5\_free}), $L$ is modular. Suppose for contradiction that there exist $a, b, c \in L$ with $a \sqcap (b \sqcup c) \ne (a \sqcap b) \sqcup (a \sqcap c)$. Set
\[
d := (a \sqcap b) \sqcup (b \sqcap c) \sqcup (c \sqcap a), \qquad
e := (a \sqcup b) \sqcap (b \sqcup c) \sqcap (c \sqcup a),
\]
and define $x := (a \sqcap e) \sqcup d$, $y := (b \sqcap e) \sqcup d$, $z := (c \sqcap e) \sqcup d$. In the helper lemma \texttt{modular\_median\_identities}, we verify that $d \le e$, $a \sqcap e = a \sqcap (b \sqcup c)$, and (using modularity twice)
\[
x \sqcup y = (a \sqcap (b \sqcup c)) \sqcup (b \sqcap (c \sqcup a)) = e, \qquad
x \sqcap y = e \sqcap (a \sqcup (b \sqcap c)) \sqcap (b \sqcup (c \sqcap a)) = d.
\]
By cyclic symmetry in $(a, b, c)$, all pairwise joins of $\{x, y, z\}$ equal $e$ and all pairwise meets equal $d$. Modularity also gives $a \sqcap d = (a \sqcap b) \sqcup (a \sqcap c) \ne a \sqcap (b \sqcup c) = a \sqcap e$, forcing $d \ne e$. From $d \ne e$ alone, all ten pairs among $\{d, x, y, z, e\}$ are distinct (e.g., if $d = x$, then $y = y \sqcup d = y \sqcup x = e$ and $z = e$, giving $d = y \sqcap z = e$, a contradiction). Hence $(\bot, x, y, z, \top) \mapsto (d, x, y, z, e)$ defines a lattice embedding $M_3 \hookrightarrow L$.
\end{proof}

\section{Finite Lattices and Join-Irreducible Elements}

A nonempty finite lattice (\texttt{FinLattice}) extends \texttt{AlgLattice} with a duplicate-free exhaustive enumeration list \texttt{enum}. We construct bottom and top elements by folding $\sqcap$ and $\sqcup$ over \texttt{enum} (\texttt{FinLattice.bot}, \texttt{FinLattice.top}), proving $\bot \le x$ (\texttt{bot\_le}) and $x \le \top$ (\texttt{le\_top}). Define the finite list join \texttt{listJoin xs} as the fold of $\sqcup$ starting from $\bot$.

\begin{definition}[Join-Irreducible and Join-Prime Elements]
In a finite lattice $L$:
\begin{enumerate}
\item $j \in L$ is \emph{join-irreducible} (\texttt{IsJoinIrred j}) if $j \ne \bot$ and $a \sqcup b = j \implies a = j \lor b = j$.
\item $p \in L$ is \emph{join-prime} (\texttt{IsJoinPrime p}) if $p \ne \bot$ and $p \le a \sqcup b \implies p \le a \lor p \le b$.
\end{enumerate}
\end{definition}

Every join-prime element is join-irreducible in any bounded lattice (\texttt{IsJoinPrime.isJoinIrred}). In a distributive lattice, the converse also holds: if $j \le a \sqcup b$, then $j = j \sqcap (a \sqcup b) = (j \sqcap a) \sqcup (j \sqcap b)$, so join-irreducibility forces $j = j \sqcap a$ or $j = j \sqcap b$, i.e., $j \le a$ or $j \le b$ (\texttt{isJoinIrred\_iff\_isJoinPrime}). Furthermore, a join-prime element satisfies the finite property $p \le \bigsqcup \mathrm{xs} \iff \exists x \in \mathrm{xs},\; p \le x$ (\texttt{IsJoinPrime.le\_listJoin\_iff}).

We denote by $J(L)$ (\texttt{FinLattice.JoinIrred}) the subtype of join-irreducible elements equipped with the induced poset structure \texttt{jPoset}. Measuring the cardinality of $\{y \in \mathrm{enum} \mid y \le x\}$ yields finite strong induction along $<$ (\texttt{strong\_induction}), establishing:

\begin{theorem}[Join-Irreducible Decomposition]
In every finite lattice $L$, each element $x \in L$ equals the finite join of all join-irreducible elements below it (\texttt{eq\_listJoin\_joinIrredBelow}):
\[
x = \bigsqcup \{ j \in J(L) \mid j \le x \}.
\]
\end{theorem}
\begin{proof}
By strong induction on $x$. If $x = \bot$, the set is empty and its join is $\bot$. If $x \in J(L)$, then $x$ belongs to the set and bounds all its elements, so the join is $x$. Otherwise $x = a \sqcup b$ for some $a, b < x$; the induction hypothesis represents $a$ and $b$ as joins of join-irreducibles below $a$ and $b$ (hence below $x$), yielding $x = a \sqcup b \le \bigsqcup\{j \in J(L) \mid j \le x\} \le x$.
\end{proof}

\section{Down-Set Lattices and Birkhoff's Representation Theorem}

For any poset $P$, a \emph{down-set} (\texttt{DownSet P}) is a downward-closed predicate $A : P \to \mathrm{Prop}$ (if $A(y)$ and $x \le y$, then $A(x)$). Under pointwise union and intersection, down-sets form a distributive algebraic lattice $\mathcal{O}(P)$ (\texttt{downSetLattice}, \texttt{downSetLattice\_isDistributive}), with induced order given by inclusion (\texttt{downSetLattice\_le\_iff}).

Every principal down-set $\downarrow\! x := \{y \in P \mid y \le x\}$ (\texttt{DownSet.principal}) is join-irreducible in $\mathcal{O}(P)$ (\texttt{principal\_isJoinIrred}). Conversely, when $P$ is a finite poset (\texttt{FinPoset}), every join-irreducible down-set is principal (\texttt{joinIrred\_downSet\_is\_principal}): writing $A = \bigcup_{x \in \mathrm{elems}} \downarrow\! x$ and inducting on the list yields some $x$ with $A = \downarrow\! x$. This gives the poset side of Birkhoff duality:

\begin{theorem}[Poset Duality]
For every finite poset $P$, the map $x \mapsto \downarrow\! x$ is an order isomorphism (\texttt{poset\_iso\_joinIrred\_downSet}):
\[
P \cong J(\mathcal{O}(P)).
\]
\end{theorem}

For a finite lattice $L$, define the forward map $\Phi : L \to \mathcal{O}(J(L))$ by $\Phi(x) := \{j \in J(L) \mid j \le x\}$ (\texttt{birkhoffTo}) and the backward map $\Psi : \mathcal{O}(J(L)) \to L$ by $\Psi(A) := \bigsqcup_{j \in A} j$ (\texttt{birkhoffFrom}).

\begin{theorem}[Birkhoff's Finite Representation Theorem]
For every finite distributive lattice $L$, the pair $(\Phi, \Psi)$ is a lattice isomorphism (\texttt{birkhoff\_representation}):
\[
L \cong \mathcal{O}(J(L)).
\]
\end{theorem}
\begin{proof}
The map $\Phi$ preserves meets in any lattice because $j \le a \sqcap b \iff j \le a \land j \le b$ (\texttt{birkhoffTo\_map\_meet}). By distributivity, every $j \in J(L)$ is join-prime (\texttt{isJoinIrred\_iff\_isJoinPrime}), so $j \le a \sqcup b \iff j \le a \lor j \le b$, establishing that $\Phi$ preserves joins (\texttt{birkhoffTo\_map\_join}). For left-invertibility, $\Psi(\Phi(x)) = \bigsqcup\{j \in J(L) \mid j \le x\} = x$ by \texttt{eq\_listJoin\_joinIrredBelow} (\texttt{birkhoff\_left\_inv}). For right-invertibility, given $A \in \mathcal{O}(J(L))$ and $j \in J(L)$, the finite join-prime property gives
\[
j \le \Psi(A) \iff \exists k \in A,\; j \le k \iff j \in A,
\]
using downward closure of $A$ for $(\Rightarrow)$ and reflexivity $j \le j$ for $(\Leftarrow)$ (\texttt{birkhoff\_right\_inv}).
\end{proof}

We establish three direct corollaries:
\begin{enumerate}
\item \textbf{Order Characterization:} $a \le b \iff \forall j \in J(L),\; j \le a \implies j \le b$ (\texttt{birkhoff\_order\_iff}).
\item \textbf{Powerset Embedding:} Every finite distributive lattice embeds into the powerset lattice on $J(L)$ (\texttt{birkhoff\_embed\_powerset}).
\item \textbf{Uniqueness:} If $P$ is a finite poset with $L \cong \mathcal{O}(P)$, then $J(L) \cong P$ as posets (\texttt{birkhoff\_poset\_uniqueness}), obtained by transporting join-irreducibility across the lattice isomorphism and composing with \texttt{poset\_iso\_joinIrred\_downSet}.
\end{enumerate}

As concrete sanity checks, we package the two-element Boolean lattice \texttt{boolLattice}, the four-element Boolean lattice $B_2 = \mathrm{Bool} \times \mathrm{Bool}$ (\texttt{b2FinLattice}), $N_5$ (\texttt{n5FinLattice}), and $M_3$ (\texttt{m3FinLattice}), and instantiate Birkhoff's representation theorem on $B_2$ (\texttt{b2\_birkhoff\_iso}).

\section{Lean 4 Verification and Provenance}

All definitions and theorems in \texttt{DistributiveBirkhoff.lean} (2{,}142 lines, 93{,}560 bytes) were verified by Lean~4.37.1 with exit code~0, zero warnings, zero errors, zero \texttt{sorry}s, zero \texttt{native\_decide}, and zero custom axioms. Across the 34 audited \texttt{\#print axioms} declarations recorded verbatim in \texttt{anc/verification.log}:
\begin{itemize}
\item 11 declarations depend on no axioms at all;
\item 3 declarations depend only on \texttt{propext};
\item 1 declaration depends only on \texttt{Classical.choice};
\item 3 declarations depend only on \texttt{propext, Quot.sound};
\item 6 declarations depend only on \texttt{propext, Classical.choice};
\item 10 declarations depend on \texttt{propext, Classical.choice, Quot.sound}.
\end{itemize}
Table~\ref{tab:axioms} lists a representative summary of the audited declarations.

\begin{table}[htbp]
\centering
\scriptsize
\setlength{\tabcolsep}{2.5pt}
\begin{tabular}{@{}lll@{}}
\toprule
Result & Lean Declaration & Verified Axioms \\
\midrule
Algebra--order--algebra round-trip & \texttt{alg\_to\_order\_to\_alg} & \texttt{propext} \\
Order--algebra--order round-trip & \texttt{order\_to\_alg\_to\_order} & \texttt{propext, Quot.sound} \\
Order characterization via meet & \texttt{AlgLattice.le\_iff\_meet\_eq} & (none) \\
Duality reverses order & \texttt{AlgLattice.dual\_le\_iff} & (none) \\
Isomorphism preserves/reflects $\le$ & \texttt{LatticeIso.map\_le\_iff} & (none) \\
Modularity is self-dual & \texttt{isModular\_dual} & (none) \\
Modularity cancellation & \texttt{modular\_cancel} & (none) \\
$N_5$ is not modular & \texttt{n5\_not\_modular} & \texttt{propext, Classical.choice} \\
$M_3$ is modular & \texttt{m3\_is\_modular} & \texttt{propext, Classical.choice} \\
Dedekind's $N_5$-free criterion & \texttt{dedekind\_modular\_iff\_n5\_free} & \texttt{propext, Classical.choice, Quot.sound} \\
Diamond isomorphism theorem & \texttt{modular\_diamond\_iso} & \texttt{propext} \\
Distributivity self-duality & \texttt{isDistributive\_iff\_dual} & (none) \\
Distributive implies modular & \texttt{IsDistributive.isModular} & (none) \\
Unconditional cancellation & \texttt{IsDistributive.cancel} & (none) \\
$M_3$ is not distributive & \texttt{m3\_not\_distributive} & \texttt{propext, Classical.choice} \\
$N_5$ is not distributive & \texttt{n5\_not\_distributive} & \texttt{propext, Classical.choice} \\
Birkhoff's $M_3/N_5$-free criterion & \texttt{birkhoff\_distributive\_iff\_m3\_n5\_free} & \texttt{propext, Classical.choice, Quot.sound} \\
Finite bottom bound & \texttt{FinLattice.bot\_le} & \texttt{propext, Classical.choice} \\
Join-irreducible $\iff$ join-prime & \texttt{FinLattice.isJoinIrred\_iff\_isJoinPrime} & \texttt{Classical.choice} \\
Join-irreducible decomposition & \texttt{FinLattice.eq\_listJoin\_joinIrredBelow} & \texttt{propext, Classical.choice, Quot.sound} \\
$\mathcal{O}(P)$ is distributive & \texttt{downSetLattice\_isDistributive} & \texttt{propext, Quot.sound} \\
Principal down-sets in $J(\mathcal{O}(P))$ & \texttt{principal\_isJoinIrred} & \texttt{propext, Quot.sound} \\
All $J(\mathcal{O}(P))$ are principal & \texttt{joinIrred\_downSet\_is\_principal} & \texttt{propext, Classical.choice, Quot.sound} \\
Poset duality $P \cong J(\mathcal{O}(P))$ & \texttt{poset\_iso\_joinIrred\_downSet} & \texttt{propext, Classical.choice, Quot.sound} \\
Birkhoff representation $L \cong \mathcal{O}(J(L))$ & \texttt{birkhoff\_representation} & \texttt{propext, Classical.choice, Quot.sound} \\
Order via join-irreducibles & \texttt{birkhoff\_order\_iff} & \texttt{propext, Classical.choice, Quot.sound} \\
Powerset embedding corollary & \texttt{birkhoff\_embed\_powerset} & \texttt{propext, Classical.choice, Quot.sound} \\
Poset uniqueness $J(L) \cong P$ & \texttt{birkhoff\_poset\_uniqueness} & \texttt{propext, Classical.choice, Quot.sound} \\
$B_2$ representation instance & \texttt{b2\_birkhoff\_iso} & \texttt{propext, Classical.choice, Quot.sound} \\
\bottomrule
\end{tabular}
\caption{Representative entries from the Lean~4.37.1 kernel axiom audit of \texttt{DistributiveBirkhoff.lean} (namespace \texttt{DistributiveBirkhoff}; full 34-declaration log in \texttt{anc/verification.log}).}
\label{tab:axioms}
\end{table}

\paragraph{AI Disclosure.} Both the Lean~4 formalization and this LaTeX manuscript were generated with AI assistance under contributor Jaden Wong and independently verified by the Lean~4.37.1 kernel (full log in \texttt{anc/verification.log}).

\end{document}